\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\N}{\mathcal N}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\tp}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\definecolor{pine}{HTML}{00796F}
\definecolor{clay}{HTML}{B14B21}
\definecolor{nav}{HTML}{204571}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}

\title[Three observations at every order]{Three observations at every order for Gaussian regression and the sharp derivative order for ridge recovery}
\hypersetup{pdftitle={Three observations at every order for Gaussian regression and the sharp derivative order for ridge recovery}}
\subjclass[2020]{Primary 62G08, 62H25; Secondary 62G05, 15A69}
\keywords{Gaussian regression, Hermite polynomial, ridge function, unbiased estimation, Prony method}
\newcommand{\ii}{\mathrm i}

\hypersetup{pdfauthor={Eren Ercan},pdftitle={Three observations at every order for Gaussian regression and the sharp derivative order for ridge recovery}}
\begin{document}
\begin{abstract}
Let $X$ be Gaussian with unknown mean and covariance. The ratio of its response-weighted moment generating function to its ordinary one has derivatives of every order. After multiplication by the cube of the ordinary transform, each derivative has an unbiased kernel on three independent observations. The same complex contrast works at all orders. Even for scalar $X$ and a binary response, no kernel on two observations works at the origin for any order at least two.

For a conditional mean given by a sum of $r$ nonpolynomial ridge profiles and an affine function, one generic probe and contractions of one derivative of order $\max(2,2r-1)$ recover all directions at population level. This derivative order is optimal for one homogeneous derivative in dimension at least two. When the $s$th powers of the directions are linearly independent, order $2s+1$ suffices within that class. The number of directions can exceed the input dimension. The contractions can be averaged over all distinct triples in work linear in the sample size for fixed order and dimension.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\setlength{\textfloatsep}{11pt plus 2pt minus 2pt}
\setlength{\intextsep}{10pt plus 2pt minus 2pt}
\tableofcontents
\begin{center}\small\renewcommand{\arraystretch}{1.10}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.145\textwidth}@{}}\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Proof}\\ \midrule
Unknown Gaussian law & One complex contrast for every derivative order & \ref{thm:identity}\\
Two observations & Impossibility even for one real input and binary labels & \ref{thm:lower}\\
Distinct triples & Contractions from truncated products of single sums & \ref{prop:fast}\\
Many ridge directions & Recovery by two projections and lifted moments & \ref{thm:recover}\\
One derivative & Optimal order and a smaller order under linear independence & \ref{thm:order}, \ref{thm:pencil}\\
Limits & No fixed finite set of probes works for all profiles & \ref{prop:blind}\\
\bottomrule\end{tabularx}\end{center}

\section{A complex contrast with a real second moment}
Let $X\in\R^d$ have Gaussian law $\N(\mu,\Sigma)$ with $\Sigma$ positive definite, and let $Y$ be real with $\E Y^2<\infty$. Extend the dot product bilinearly without conjugation. For $z\in\mathbb C^d$ set
\[
 M(z)=\E e^{z\tp X},\qquad B(z)=\E Ye^{z\tp X},\qquad
 F(z)=B(z)/M(z).
\]
The functions are entire. Cauchy--Schwarz bounds the response transform and all its derivatives on compact sets, and $M(z)=\exp(\mu\tp z+z\tp\Sigma z/2)$ never vanishes. Taking $z=\ii t$ uses bounded Fourier weights.

At the origin the second derivative is
\[
 \nabla^2 F(0)=\E Y\{(X-\mu)(X-\mu)\tp-\Sigma\}.
\]
Estimating $\mu,\Sigma$ on the same sample before multiplying the factors changes the expectation. Higher derivatives involve all the contractions of Gaussian Hermite polynomials. The following identity removes both parameters from the statistic at once.

\begin{theorem}\label{thm:identity}
For three independent copies $(X_j,Y_j)$, put
\[
 \omega=e^{2\pi\ii/3},\qquad U=X_1+\omega X_2+\omega^2 X_3,\qquad T=X_1+X_2+X_3.
\]
For every integer $m\ge0$ and every $z\in\mathbb C^d$,
\begin{equation}\label{eq:all}
 \boxed{\ \E\,Y_1 e^{z\tp T}U^{\otimes m}
             =M(z)^3\nabla^m F(z).\ }
\end{equation}
At the origin one may take real parts. At every $z$ the tensor $U^{\otimes m}$ may be replaced by its real part without changing the expectation.
\end{theorem}
\begin{proof}
For $w\in\mathbb C^d$ the generating function factors as
\begin{align*}
 \E Y_1 e^{z\tp T+w\tp U}
 &= B(z+w)M(z+\omega w)M(z+\omega^2 w)\\
 &= F(z+w)\prod_{a\in\{1,\omega,\omega^2\}}M(z+aw)
 =F(z+w)M(z)^3 .
\end{align*}
The linear terms in $w$ have coefficient $1+\omega+\omega^2=0$, and the quadratic terms have coefficient $1+\omega^2+\omega^4=0$. Differentiate at $w=0$. Interchanging observations two and three conjugates $U$ and leaves the other factors unchanged.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \a/\b/\c/\col in {0/{1}/{1}/nav,120/{\omega}/{\omega^2}/pine,240/{\omega^2}/{\omega}/clay}{
 \draw[thick,\col,->] (2,1.85)--++(\a:1.46) node[shift={(\a:.34)}] {$\b$};
 \draw[thick,\col,->] (8.7,1.85)--++({2*\a}:1.46) node[shift={({2*\a}:.34)}] {$\c$};
}
\node at (2,-.35) {Linear coefficient sum};
\node at (8.7,-.35) {Quadratic coefficient sum};
\draw[clay,thick,->] (4.42,1.85)--(6.78,1.85) node[midway,above] {square};
\end{tikzpicture}
\caption{Colour tracks the observation. Squaring the coefficients exchanges the two nonreal roots. Their two cancellations remove the entire Gaussian log transform in the perturbation variable. The remaining response factor is translated, so every Taylor coefficient is available.}
\label{fig:roots}
\end{figure}

For $m=2$ put $\Delta_{ij}=X_i-X_j$ and $\operatorname{sym}(A)=(A+A\tp)/2$. Expansion gives
\[
 \Re(UU\tp)=\operatorname{sym}(\Delta_{12}\Delta_{13}\tp)
                       -\tfrac12\Delta_{23}\Delta_{23}\tp.
\]
Consequently the familiar subtraction in a three-row Hessian estimate is the real part of a complex square. At a nonzero frequency the scalar $M(\ii t)^3$ can be very small. Direction recovery below uses only ratios of tensor coordinates. Estimating the unscaled derivative at a general frequency is a different problem.

Higher score tensors for learning are developed in~\cite{JSA,SAJ}. The factorization here concerns the number of independent observations required to remove unknown Gaussian parameters. It does not require smoothness of the conditional mean.

\begin{proposition}\label{prop:gauss}
If a real scalar $X$ has a finite moment generating function near zero, the identity at order three for $Y=1$ at every real $z$ near zero forces $X$ to be Gaussian, allowing a constant.
\end{proposition}
\begin{proof}
Write $K=\log M$ near zero and use the first line of the generating function proof with $Y=1$. The first two derivatives of the logarithm in $w$ vanish, while the third is $3K'''(z)$. The right side in \eqref{eq:all} is zero at order three, so $K'''$ vanishes. Matching moment generating functions now gives the result.
\end{proof}

\section{Why two observations cannot suffice}
Write $H_m(x;\sigma^2)$ for the coefficient specified by
\[
 \exp(tx-\sigma^2t^2/2)=\sum_{m\ge0} H_m(x;\sigma^2)t^m/m!.
\]
Thus $F^{(m)}(0)=\E Y H_m(X-\mu;\sigma^2)$ for scalar normal $X$ by differentiation.

\begin{theorem}\label{thm:lower}
Fix $m\ge2$. No integrable statistic of two independent observations, even allowing independent randomization, has expectation $F^{(m)}(0)$ for all $X\sim\N(\mu,\sigma^2)$ with unknown $\mu\in\R$ and $\sigma^2>0$ and all conditional Bernoulli laws for $Y$.
\end{theorem}
\begin{proof}
Average out randomization and symmetrize the statistic. Write $K_{ab}(x,z)$ for its value at labels $a,b$. These functions are integrable under each Gaussian product by taking independent fair labels. At conditional success probability $\epsilon f(x)$, $0\le f\le1$, the coefficient of $\epsilon$ in its expectation must equal the coefficient in the requested expectation. For $P=\N(\mu,\sigma^2)$ this gives
\[
 \int f(x)\int 2(K_{10}-K_{00})(x,z)\dd P(z)\dd P(x)
   =\int f(x)H_m(x-\mu;\sigma^2)\dd P(x).
\]
All $f$ are allowed, hence the inner integral is the Hermite polynomial for almost every $x$. Write $G=2(K_{10}-K_{00})$.

Fix $\mu_0$ and $\sigma,\tau>0$, and average this identity in $\mu\sim\N(\mu_0,\tau^2)$. For almost every $x$, the absolute integral in $z$ under $\N(\mu_0,\sigma^2+\tau^2)$ is finite by the same identity's integrability hypothesis at the larger variance. Thus Fubini and positivity of the Gaussian densities permit this average, despite the parameter-dependent null sets. The left side becomes the same integral at mean $\mu_0$ and variance $\sigma^2+\tau^2$. Its required generating function is
\[
 e^{t(x-\mu_0)-(\sigma^2+\tau^2)t^2/2}.
\]
Averaging the right-hand polynomial instead gives the coefficient in
$e^{t(x-\mu_0)-(\sigma^2-\tau^2)t^2/2}$. At order $m$ these polynomials differ in the coefficient of $(x-\mu_0)^{m-2}$ by $m(m-1)\tau^2$. They cannot agree almost everywhere.
\end{proof}

At order one, $Y_1(X_1-X_2)$ suffices at zero. The third observation first becomes necessary at order two and suffices thereafter. The lower bound concerns unbiased estimation uniformly over response laws. It does not lower bound the number of observations for a prescribed approximation error.

\section{All distinct triples from one pass}
A contraction of \eqref{eq:all} with $m$ vectors replaces $U^{\otimes m}$ by a product of linear forms. The following computation is convenient when those vectors have few distinct values. It specifies which diagonal terms to remove when reusing data.

\begin{proposition}\label{prop:fast}
For $n\ge3$ independent rows, the average over all ordered distinct triples of a contraction with $k$ different directions of multiplicities $m_1,\ldots,m_k$ can be evaluated with
\[
 O\left(nkd+n k\prod_{j=1}^k(m_j+1)+
                 \left(\prod_{j=1}^k(m_j+1)\right)^2\right)
\]
arithmetic operations after computing the $n$ scalar probe weights. Storage for the accumulated polynomials is $O(\prod_j(m_j+1))$ for fixed $k$.
\end{proposition}
\begin{proof}
Use variables $s_j$ and $w=\sum s_j v_j$. For a row $i$ define three truncated series
\[
 A_i=Y_i e^{z\tp X_i+w\tp X_i},\quad
 B_i=e^{z\tp X_i+\omega w\tp X_i},\quad
 C_i=e^{z\tp X_i+\omega^2 w\tp X_i}.
\]
Write $[A]=\sum_i A_i$, $[AB]=\sum_i A_i B_i$, and so on. Sum the seven nonempty products within single rows using their combined exponents, computing powers of each linear coordinate by scalar recursion. In the truncated polynomial ring form
\[
 [A][B][C]-[AB][C]-[AC][B]-[BC][A]+2[ABC].
\]
Inclusion and exclusion leave only the ordered distinct triples. Multiply the coefficient at $(m_1,\ldots,m_k)$ by $\prod_j m_j!/[n(n-1)(n-2)]$. This is the requested contraction. Scalar recursions and ordinary truncated convolution give the costs.
\end{proof}

For real probes in Fourier coordinates this construction uses complex coefficients of bounded exponential modulus before multiplying the contrasts. It estimates the numerator without dividing by an empirical characteristic function. If the probe or the directions are adapted to the same observations the fixed-probe unbiasedness argument need not apply.

\section{Recovering more directions than coordinates}
Suppose
\begin{equation}\label{eq:ridge}
 \E(Y\mid X)=c+b\tp X+\sum_{j=1}^r f_j(b_j\tp X),
\end{equation}
where the $b_j$ are nonzero on pairwise distinct lines. Assume the profiles are square integrable under their respective Gaussian laws and none agrees almost everywhere with a polynomial. Put $a_j=\Sigma b_j$.

\begin{lemma}\label{lem:ratio}
The function $F$ is affine plus $\sum_j g_j(a_j\tp z)$ for entire nonpolynomial $g_j$.
\end{lemma}
\begin{proof}
For $L=b_j\tp X$ of variance $s^2>0$, the residual $X-\mu-a_j(L-\E L)/s^2$ is Gaussian independent of $L$ by its zero covariance. Its transform cancels in the quotient, leaving
\[
 g_j(v)=\frac{\E f_j(L)e^{v(L-\E L)/s^2}}
                   {\E e^{v(L-\E L)/s^2}}.
\]
The affine part gives an affine response under exponential tilting. A polynomial profile of degree at most $k$ is mapped to its expectation under the shifted law $L+v$, a triangular operator with unit diagonal on monomials. Thus a polynomial ratio would agree with that of a polynomial profile. Subtracting and taking imaginary $v$ gives a finite signed measure with zero Fourier transform, hence equality of the profiles almost everywhere.
\end{proof}

\begin{theorem}\label{thm:recover}
Suppose $1\le r\le R$ for a known integer $R$. Put $m=\max(2,2R-1)$. At one generic real frequency $t$ and two generic real vectors $u,v$, the number of directions and all their lines are determined by at most $2R+dR$ contractions of $M(\ii t)^3\nabla^m F(\ii t)$ and the covariance $\Sigma$. Generic means outside a set of Lebesgue measure zero. No independence of the matrices $a_ja_j\tp$ is required.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:ratio} the tensor is $\sum_j c_j a_j^{\otimes m}$ with $c_j=M(\ii t)^3 g_j^{(m)}(\ii t\tp a_j)$. Each coefficient is nonzero for almost every $t$ since the derivative is entire and nonzero as a function. Choose $u,v$ with $u\tp a_j\ne0$ and all $\lambda_j=v\tp a_j/(u\tp a_j)$ distinct. These exclusions are finitely many proper polynomial equations by nonproportionality.

Contract with $m-k$ copies of $u$ and $k$ copies of $v$, $0\le k<2R$. The resulting numbers are
\[
 s_k=\sum_j w_j\lambda_j^k,\qquad w_j=c_j(u\tp a_j)^m\ne0 .
\]
The Hankel matrix $(s_{k+l})_{0\le k,l<R}$ factors as a Vandermonde matrix times $\diag(w)$ times its transpose. Its rank is $r$, since the left factor has full column rank and the right has full row rank, even over the complex numbers. The leading $r$ by $r$ block is invertible. Solve
$\sum_{\ell=0}^{r-1}d_\ell s_{k+\ell}=-s_{k+r}$ for $0\le k<r$. The monic polynomial with these lower coefficients has roots $\lambda_j$ by the same Vandermonde factorization. This is the classical Prony step. Solve the first $r$ moment equations for the weights.

Replace one $u$ by the coordinate vector $e_i$ for $0\le k<r$. The resulting sums have the same nodes and weights $w_j(a_j)_i/(u\tp a_j)$. Another Vandermonde solve for each $i$ therefore recovers $a_j/(u\tp a_j)$. Applying $\Sigma^{-1}$ gives the requested lines. The covariance is itself determined by the input distribution.
\end{proof}

The extraction uses a derivative of high order, even though its unbiased kernel has order three as a statistic. These are different costs. The number of rows for stable empirical separation can be large, particularly for nearly colliding projected nodes or small coefficients. Earlier results on identification of ridge sums include Buhmann and Pinkus~\cite{BP}. The calculation here gives a particular Gaussian observation protocol.

\section{The least order at a single frequency}
The preceding theorem uses one homogeneous derivative. To ask for its optimal order, give the observer the entire tensor at the chosen frequency and even the Gaussian law. The frequency can be independent and continuously distributed. The observer must recover the lines almost surely for each fixed model.

\begin{theorem}\label{thm:order}
In dimension $d\ge2$ the least order for this problem over \eqref{eq:ridge}, $1\le r\le R$, is $\max(2,2R-1)$. The lower bound holds for the standard Gaussian and bounded trigonometric profiles, allowing the affine term. In particular it holds for every measurable rule for recovering lines from this tensor and the frequency.
\end{theorem}
\begin{proof}
The upper bound is Theorem~\ref{thm:recover}. For $R\ge2$ and $0\le m\le2R-2$ set $r=R$ and use directions $a_j=(1,\lambda_j,0,\ldots,0)$ with $\lambda_1<\cdots<\lambda_R$. Use multiples of $\cos$ when $m$ is even and $\sin$ when $m$ is odd, taking sign $(-1)^{\lfloor m/2\rfloor}$ and positive amplitudes $h_j$. Gaussian averaging translates each trigonometric function and multiplies it by $\exp(-\norm{a_j}^2/2)$. At any fixed $t$ the derivative therefore has coefficients
\[
 w_j=h_j\exp(-\norm{a_j}^2/2)\cosh(t\tp a_j)>0
\]
in front of $a_j^{\otimes m}$. This is an invertible change of the amplitude coordinates. Even if one gives the observer all the numbers
\[
 \sum_{j=1}^R w_j\lambda_j^k,\quad 0\le k\le 2R-2,
\]
which include every tensor entry, the nodes vary along a smooth curve of solutions. Indeed a dependence on the Jacobian rows would give a polynomial of degree at most $2R-2$ with a double zero at each node. The Jacobian thus has full row rank. The weight columns are independent by Vandermonde, so the one-dimensional kernel moves at least one node.

For clarity about the order of the quantifiers, take a smooth probability density on a bounded open set of the ordered nodes and positive amplitudes, independently of $t$. For each fixed $t$ the inverse function theorem gives local coordinates consisting of the displayed moments and one varying node. A measurable prediction from the moments is right on a null set in each chart by Fubini. A countable cover and another application of Fubini give failure at almost every frequency for almost every model under this density. The argument also allows independent randomization.

For $R=1$, order zero fails already by the cosine construction with one moment. At order one use one sine and add an arbitrary real linear form in the first two coordinates. Its two coefficients translate the two real entries of the gradient freely. With an independent density for these coefficients the gradient and the node are local coordinates at fixed amplitude and frequency, so the same argument applies.
\end{proof}

\begin{proposition}\label{thm:pencil}
If $a_1^{\otimes s},\ldots,a_r^{\otimes s}$ are independent for a known $s\ge1$, then the derivative of order $2s+1$ at one generic frequency determines $r$ and all lines within this class. In particular independent directions need only a cubic tensor.
\end{proposition}
\begin{proof}
Apply the three-way decomposition of Leurgans, Ross and Abel~\cite{LRA} to groups of $s,s,1$ slots. Here is the calculation over the complex numbers. With $A$ the matrix of the independent powers, contracting the last slot with $u$ gives
$B_u=A\diag(c_j u\tp a_j)A\tp$, where the derivative coefficients $c_j$ are nonzero at generic frequency. For generic $u$ the range is the column space of $A$ and the kernel is $\ker A\tp$. Define $B_u x\mapsto B_v x$ on this range. This is well defined and has the columns of $A$ as eigenvectors with distinct eigenvalues $v\tp a_j/(u\tp a_j)$ for generic $v$. Contracting each eigenvector in $s-1$ generic slots returns the line of $a_j$, after which one applies $\Sigma^{-1}$.
\end{proof}

\newpage
\begin{proposition}\label{prop:blind}
No fixed finite list of probes and finite derivative orders identifies every nonpolynomial profile, even on one prescribed line.
\end{proposition}
\begin{proof}
The requested coordinates give finitely many real linear functionals on profiles, separating real and imaginary parts. Use more distinct positive-frequency cosine functions than these constraints. A nonzero real combination lies in the common kernel. It cannot be a polynomial almost everywhere. Continuity would give equality everywhere, boundedness would force a constant, and the distinct exponential frequencies are linearly independent by differentiation at zero and a Vandermonde determinant. This profile and twice the same profile agree on the entire fixed list.
\end{proof}

\subsection*{A question}
For fixed $d,R$ and bounded responses, what is the minimax sample size for recovering the lines to angular error $\delta$ with probability $0.9$, given lower bounds on the separation of the projected nodes and the moduli of the weights in Theorem~\ref{thm:recover}, and upper and lower spectral bounds on the unknown covariance? Here the frequency and unit projection vectors are fixed and known, and the lower bounds apply at that frequency.

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}